\documentclass[12pt,letterpaper]{amsart}
\usepackage{lmodern,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An all-prime 6/11 bound for factorial residues and representation by products of six factorials}}
\newcommand{\F}{\mathbb F_p}
\newcommand{\cL}{\mathcal L}
\newtheorem*{proposition}{Proposition}
\newtheorem*{theorem}{Theorem}
\title[$6/11$ and six factorials]{An all-prime $6/11$ bound for factorial residues and representation by products of six factorials}
\author{Octavio A. Agustín-Aquino}
\address{Instituto de Física y Matemáticas, Universidad Tecnológica de la Mixteca, Huajuapan de León, Oaxaca, México}
\email{octavioalberto@mixteco.utm.mx}
\author{José Hernández Santiago}
\address{Facultad de Matemáticas No. 2, Universidad Autónoma de Guerrero, Ciudad Altamirano, Guerrero, México}
\email{15620@uagro.mx}
\date{December 3, 2026}
\begin{document}
\begin{abstract}We improve the exponent in Hu's bound for the number of distinct factorials modulo $p$ from $8/15$ to $6/11$, using Lewko's prime-field Szemerédi--Trotter theorem. We use this result to prove that every nonzero residue modulo $p$ is the product of six factorials for sufficiently large primes and that the arguments of such factorials are $O(p^{187/202})$.
\end{abstract}
\maketitle

\section{Introduction}

The distribution of the factorials modulo a prime number is a well-established theme in number theory: the literature
on the topic already gives an idea of the interest it has aroused throughout the years (see, for instance, \cite{r-s}, \cite[p. 381]{guy}, \cite{cvz}, \cite{gls}, \cite{gl}, \cite{k-m}, or \cite{gssv}). For an integer $N$ with $2 \leq N \leq p$, let
\[
  A_{N} = \{n! \bmod p : 1 \leq n \leq N\} \subseteq \F.
\]

Although $A_{p}$ is expected to cover a positive proportion of $\F$, going beyond
the square-root bound $|A_{N}| \gg N^{1/2}$ has proved difficult. Recently,
Hu~\cite{hu} broke this barrier and established $|A_{p}| \gg p^{8/15}$ by applying
a Cartesian incidence bound to a family of lines determined by consecutive
factorials. Hu obtained the exponent $8/15$ for the full set of nonzero factorial residues, but it is worth noting that applying his argument to the initial segment gives $|A_N|\gg N^{8/15}$.
In Section~\ref{S:Bound}, we replace that step with Lewko's prime-field Szemer\'edi--Trotter theorem~\cite[Theorem~1, (4)]{lewko}, gaining
$2/165$ in the exponent and proving that $|A_{N}| \gg N^{6/11}$ for every prime
$p$ and every $2 \le N \le p$.

A closely related question
has to do with the number of
factorials
needed to represent every
nonzero residue class $\lambda \in \F^\times$ as a product of them and the
size of the arguments figuring in such representations. Building on multiplicative character sum estimates of
García~\cite{garcia}, Garaev and Hernández~\cite[Theorem~2]{gh} proved that
for sufficiently large primes $p$, every $\lambda \in \F^\times$ is a product of
seven factorials $n_{i}!$ with $n_{i} \ll p^{11/12}(\log p)^{-1/2}$. In
Section~\ref{S:SixFactorials}, we combine the incidence mechanism of
Section~\ref{S:Bound} with Vinh's finite-field incidence bound~\cite{vinh} to
establish product-set growth for $A_{N} A_{N}$, which reduces the number of factors
from seven to six. Together with García's estimate~\cite[Theorem~3.1]{garcia},
this yields six-factorial representations with
$\max_{1 \leq i \leq 6} n_{i} \ll p^{255/274}$ from Hu's $8/15$ bound and
$\max_{1 \leq i \leq 6} n_i \ll p^{187/202}$ from our $6/11$ bound.

Throughout this note, $[P]$ denotes the Iverson bracket, which evaluates to $1$
if $P$ is true and to $0$ otherwise~\cite[pp.~24--25]{gkp}.

\section{A bound for factorial residues}\label{S:Bound}
\begin{proposition}
For every prime $p$ and $2\leq N\leq p$, the set $A_{N}=\{n!\bmod p \colon 1\le n\leq N\}$ satisfies
$|A_{N}|\gg N^{6/11}$ with an absolute implied constant.
\end{proposition}

\begin{proof} The argument follows Hu's proof, but in the last step Stevens and de Zeeuw's theorem is replaced by Lewko's version of the Szemerédi--Trotter theorem. Write $m=|A_{N}|$ and $F_{n}=n!\bmod p$, including $F_{0}=F_{1}=1$. Suppose at first that $2\leq N \leq p-1$.

For $a\in A_{N}$ put
\begin{align*}
T_{a} \colon \F^{\times}&\to \F\setminus\{a\},\\
 x&\mapsto a+a^2/x,
\end{align*}
and let
\[D(x)=|\{a\in A_{N} \colon T_a(x)\in A_{N}\}| =  \sum_{a\in A_{N}} [T_{a}(x)\in A_{N}].
\]

For $0\le n\le N-2$, the pair
$(x,a)=(F_n,F_{n+1})$ satisfies $T_a(x)=F_{n+2}$.
These pairs are distinct since $a/x=n+1$.
Thus, $\sum_{x\in A_{N}}D(x)\geq N-1$ and the  Cauchy--Schwarz inequality gives
\begin{equation} \label{first-ec}
(N-1)^2\le m\sum_{x\in A_{N}}D(x)^2.
\end{equation}

In view of the fact that
\begin{align*}
 D(x)^{2} &= \left(\sum_{a\in A_{N}}[T_{a}(x)\in A_{N}]\right)\left(\sum_{b\in A_{N}}[T_{b}(x)\in A_{N}]\right)\\
 &= \sum_{a\in A_{N}}\sum_{b\in A_{N}}[T_{a}(x)\in A_{N}][T_{b}(x)\in A_{N}]\\
 &= \sum_{a\in A_{N}}\sum_{b\in A_{N}}[(T_{a}(x),T_{b}(x))\in A_{N}^{2}],
\end{align*}
it follows that the terms in which $a=b$ contribute
at most $m^{2}$
to the sum in (\ref{first-ec}).
For $a\ne b$ write $r=b/a$. For each $x$ counted by the $(a,b)$ term, the point $(u,v)=(T_a(x),T_b(x))$ belongs to $A_{N}^{2}$ and lies on the line
\[
             v=r^2u+ar(1-r).
\]

For fixed $(a,b)$, the coordinate $u$ determines $x$. Conversely, the
slope of one such line determines $r$ up to two choices, and its $v$-intercept
determines $a$ for each choice because $r\notin \{0, 1 \}$. Therefore, if $\mathcal{L}$ is the set of lines determined by $A^{2}_{N}$ (without the diagonal), then
\[
             (N-1)^2\le m\bigl(m^2+2I(A_{N}^2,\cL)\bigr).
\]

For a finite set $P$ of points and $\cL$ distinct lines in $\F^2$, Lewko \cite[Theorem~1]{lewko} proves
\[
I(P,\cL)\leq 3(ML)^{2/3}+M+L+ML/p,
\]
where $|P|=M$ and $|\cL|=L$. Since the set
$\cL$ of distinct such lines has size $|\cL|=L\leq m^2$ and we have $M=m^{2}$ points, it yields
\[
             (N-1)^2\le 6m^{11/3}+5m^3+2m^5/p .
\]

If $m\le p^{3/4}$, then $m^{4/3}\leq p$, thus $m^{5}/p\leq m^{5}/m^{4/3} = m^{5-4/3} = m^{11/3}$. So, the right side is
at most $13m^{11/3}$. If $m>p^{3/4}$, the conclusion already holds.

For $N=p>2$, we have
\[
|A_{p}| = |A_{p-1}|+1 \geq c(p-1)^{6/11}+1 \geq cp^{6/11},
\]
for we can choose $c\leq 1$. If $p=2$ then $|A_{p}|=2\geq 2^{6/11}$.
\end{proof}

\section{Representation by six factorials}\label{S:SixFactorials}

Garaev and Hern\'andez \cite[Theorem~2]{gh} proved that every
nonzero residue modulo $p$ is a product of seven factorials $n_{i}!$ whose
arguments are
\[
 n_{i} \ll p^{11/12}(\log p)^{-1/2}.
\]

The incidence argument
above also gives a representation by six factorials, with the
following bounds on their arguments.

\begin{theorem}
For every sufficiently large prime $p$ and every $\lambda\in\F^\times$,
there exist positive integers $n_1,\ldots,n_6<p$ such that
\[
             n_1!\cdots n_6!\equiv\lambda\pmod p.
\]

Hu's $8/15$ estimate, gives
\[
             \max_{1\le i\le6}n_i\ll p^{255/274}.
\]

Using the $6/11$ estimate instead improves this to
\[
             \max_{1\le i\le6}n_i\ll p^{187/202}.
\]

All implied constants are absolute.
\end{theorem}

\begin{proof}
Let $N$ be an integer such that $2\leq N<p/2$ (to be chosen later). Put $B=A_NA_N$ and $b=|B|$. The homogeneity of
$T_a(x)=a+a^2/x$ supplies additional transitions:
\[
 T_{cF_{n+1}} (cF_n)=cF_{n+2},\]
where $c\in A_N$ and $ 0\le n\le N-2$.
All three components belong to $B$. The $(N-1)m$ pairs
$(cF_n,cF_{n+1})$ are distinct: their coordinates ratio determine
$n+1$, and then their first coordinate determine $c$.
To exploit these transitions, for any $x\in\F^\times$ let us define
\[
 D_B(x)=|\{a\in B \colon T_a(x)\in B\}| \quad \mbox{and}
\quad R_B=\sum_{x\in B}D_B(x).
\]

Thus, $R_B\ge(N-1)m$. We estimate $R_B$ by centring the second
moment over all of $\F^\times$. Since $T_a$ maps $\F^\times$
bijectively onto $\F\setminus\{a\}$,
\begin{align*}
 \sum_{x\in\F^\times}D_B(x)&=\sum_{x\in \F^{\times}}\sum_{a\in B}[T_{a}(x)\in B]\\
 &=\sum_{a\in B}\sum_{x\in \F^{\times}}[T_{a}(x)\in B]\\
 &=\sum_{a\in B}(b-1)=b(b-1).
\end{align*}

For each ordered pair $(a,d)\in B^{2}$, with $a\ne d$, define again
\[
 \ell_{a,d}:\quad v=r^2u+ar(1-r),\qquad r=d/a,
\]
and give each distinct line weight $w_\ell$ equal to the number of
such pairs producing it. The multiplicity argument from the proof of the proposition shows that $w_\ell\le2$ and
\begin{align*}
 \sum_{\ell} w_\ell&=\sum_{\ell}\sum_{a\in B}\sum_{d\in B}[\ell = \ell_{a,d}][a\neq d]\\
 &=\sum_{a\in B}\sum_{d\in B}\sum_{\ell}[\ell = \ell_{a,d}][a\neq d]\\
 &=\sum_{a\in B}\sum_{d\in B}[a\neq d]\\
 &=\sum_{a\in B}|B\setminus\{a\}|\\
 &=\sum_{a\in B}(b-1)=b(b-1).
\end{align*}

The points $(T_a(x),T_d(x))$, $x\in\F^\times$, run over
$\ell_{a,d}$ with precisely the point $(a,d)$ omitted.
In the expansion of $\sum_{x\in \mathbb{F}_{p}^{\times}} D_B(x)^2$, these $b(b-1)$ omitted points
cancel the diagonal contribution. More precisely,
\begin{align} 
\sum_{x\in\F^\times}D_B(x)^2 &=
\sum_{x\in \F^{\times}}\left(\sum_{a\in B}[T_{a}(x)\in B]\right)\left(\sum_{d\in B}[T_{d}(x)\in B]\right) \nonumber \nonumber\\
&=\sum_{a=d\in B}\sum_{x\in\F^{\times}}[T_{a}(x)\in B] \nonumber\\
&\phantom{=}+\sum_{\substack{a,d\in B\\a\neq d}}\sum_{x\in \F^{\times}}[(T_{a}(x),T_{d}(x))\in B^{2}\cap \ell_{a,d}] \nonumber \\
&=b(b-1)+\sum_{a\in B}\sum_{d\in B} [a\neq d](|\ell_{a,d}\cap B^{2}|-1) \nonumber \\
&=b(b-1)+\sum_{a\in B}\sum_{d\in B} [a\neq d](|\ell_{a,d}\cap B^{2}|)-\sum_{a\in B}\sum_{d\in B}[a\neq d] \nonumber \\
&=b(b-1)+\sum_{\ell}w_{\ell}|B^{2}\cap \ell|-b(b-1) \nonumber \\
&=\sum_\ell w_\ell\,|B^2\cap\ell|.\label{identity}
\end{align}

Now we apply Vinh's bound \cite{vinh},
\[
 I(P,\cL)\le\frac{|P||\cL|}{p}+\sqrt{p|P||\cL|},
\]
for $P=B^{2}$ and separately to the line sets $\mathcal{L}_{1}=\{\ell \colon w_\ell\ge1\}$ and
$\mathcal{L}_{2}=\{\ell \colon w_\ell=2\}$. We get
\[
I(B^{2},\mathcal{L}_{i})\leq \frac{b^{2}|\mathcal{L}_{i}|}{p}+\sqrt{p}b\sqrt{|\mathcal{L}_{i}|}
\]
for $i \in \{1, 2\}$
and $w_{\ell}=[\ell\in\cL_{1}]+[\ell\in \cL_{2}]$, whence
\begin{align*}
\sum_\ell w_\ell\,|B^2\cap\ell| &= \sum_{\ell}([\ell\in\cL_{1}]+[\ell\in \cL_{2}])\sum_{(u,v)\in B^{2}}[(u,v)\in\ell]\\
&=I(B^{2},\cL_{1})+I(B^{2},\cL_{2})\\
&\le
\frac{b^2(|\mathcal{L}_1|+|\mathcal{L}_2|)}{p}
+
\sqrt p\,b\left(\sqrt{|\mathcal{L}_1|}+\sqrt{|\mathcal{L}_2|}\right).
\end{align*}

Since $|\cL_1| + |\cL_2| = \sum_\ell w_{\ell} = b(b-1) \leq b^{2}$, we have $|\cL_{i}| \leq b^{2}$ for $i \in \{1, 2\}$; thus, $\sqrt{|\cL_{1}|} + \sqrt{|\cL_{2}|} \leq 2b$.
Combining this inequality with the identity in (\ref{identity}) we get
\[
 \sum_{x\in\F^\times}D_B(x)^2
       \le\frac{b^3(b-1)}p+2\sqrt{p}\,b^2.
\]

Writing $\mu=b(b-1)/(p-1)$ for the mean of $D_{B}(x)$ over $\mathbb{F}_{p}^{\times}$, we obtain
\[
 \begin{split}
 \sum_{x\in\F^\times}(D_B(x)-\mu)^2 &= \sum_{x\in\F^{\times}}D_{B}(x)^{2}-2\mu\sum_{x\in\F^{\times}}D_{B}(x)+(p-1)\mu^{2}\\
 &= \sum_{x\in\F^{\times}}D_{B}(x)^{2}-2(p-1)\mu^{2}+(p-1)\mu^{2}\\
 &\le\frac{b^2(b-1)(p-b)}{p(p-1)}+2\sqrt{p}\,b^2\\
 &\ll p^{1/2}b^2.
 \end{split}
\]

An application of the Cauchy--Schwarz inequality over $x\in B$ yields
\[
 \begin{split}
 R_B
 &\le b\mu+
       b^{1/2}\left(
       \sum_{x\in\F^\times}(D_B(x)-\mu)^2
       \right)^{1/2}\\
 &\ll \frac{b^3}{p}+p^{1/4}b^{3/2}.
 \end{split}
\]

Since $N\ge2$, then $N-1\geq \frac{N}{2}$ and it follows that
\begin{equation}\label{eq:six-product-growth}
             Nm\ll b^3/p+p^{1/4}b^{3/2}.
\end{equation}

We now use multiplicative characters modulo $p$,
writing $\chi_0$ for the principal character. Set
\[
 S(\chi)=\sum_{u=1}^N\sum_{v=1}^N\chi((u+v)!),
 \qquad U(\chi)=\sum_{z\in B}\chi(z).
\]

Garc\'ia's estimate \cite[Theorem~3.1]{garcia}, also recorded in \cite[Lemma~3]{gh}, gives
\begin{equation}\label{eq:six-character}
 \max_{\chi\ne\chi_0}|S(\chi)|\ll N^{7/4}p^{1/8}.
\end{equation}

Let $J_\lambda$ count the solutions of
\[
 (u_1+v_1)!(u_2+v_2)!xy\equiv\lambda\pmod p,
 \quad 1\le u_j,v_j\le N, \quad x,y\in B.
\]

Character orthogonality gives
\[
 J_\lambda=\frac1{p-1}\sum_\chi
       \chi(\lambda^{-1})S(\chi)^2U(\chi)^2,
\]
and since
\[
 S(\chi_0)=N^2, \qquad U(\chi_0)=b, \qquad  \mbox{and}  \qquad 
 \frac1{p-1}\sum_\chi|U(\chi)|^2=b,
\]
we obtain, uniformly in $\lambda\in\F^\times$,
\begin{equation}\label{eq:six-count}
 J_\lambda=\frac{N^4b^2}{p-1}
             +O\bigl(N^{7/2}p^{1/4}b\bigr).
\end{equation}

Consequently, $J_\lambda>0$ whenever
\begin{equation}\label{eq:six-positivity}
             bN^{1/2}>C_1p^{5/4},
\end{equation}
where $C_1$ is a sufficiently large absolute constant.

To ensure \eqref{eq:six-positivity}, suppose that
$bN^{1/2}\le C_1p^{5/4}$. Substituting this into
\eqref{eq:six-product-growth} gives
\[
 Nm\ll p^{11/4}N^{-3/2}+p^{17/8}N^{-3/4}.
\]

For $N\ge p^{5/6}$ the first term on the right-hand side is at most the second. Together with
\begin{equation}\label{eq:six-local}
 |A_{N}|\gg N^{\alpha},
\end{equation}
where $\alpha \in \{\frac{8}{15},\frac{6}{11}\}$, this would force
\begin{equation}\label{Eq:InequalityThatFails}
             N^{7/4+\alpha}\ll p^{17/8}.
\end{equation}

We therefore choose
\[
 N=\left\lceil Kp^{\beta(\alpha)}\right\rceil
 \qquad  \mbox{and} \qquad \beta(\alpha)=\frac{17}{14+8\alpha}
\]
with $K$ a sufficiently large absolute constant. Then inequality \eqref{Eq:InequalityThatFails} fails, so \eqref{eq:six-positivity} holds. For both values of
$\alpha$ in \eqref{eq:six-local}, we have $5/6<\beta(\alpha)<1$;
further, the inequality $p^{5/6}\le N$ and our initial condition $2N<p$ hold true for all sufficiently large $p$ in both cases.
Every solution counted by $J_\lambda$ yields six factorials:
two have arguments of the type $u_j+v_j\le2N$ and each one of $x,y\in B$
is a product of two factorials with arguments at most $N$.
Finally,
\[
 \beta\!\left(\frac8{15}\right)=\frac{255}{274}
 \qquad \mbox{and} \qquad
 \beta\!\left(\frac6{11}\right)=\frac{187}{202}
\]
which proves the two assertions.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}

During the preparation of this work, the authors used ChatGPT Astra Pro (OpenAI) and Gemini Neon (Google) to examine intermediate estimates in the proofs and to produce a Lean 4 formalisation of the arguments. The key observation of using the Szemerédi--Trotter theorem is due to the authors. The formalisation was checked with Lean 4.37.0-rc2, with the cited incidence and character-sum estimates stated as assumptions. The authors reviewed and edited the manuscript as needed and take full responsibility for the content of the published article.

\end{document}